\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Fam}{\mathcal{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\ecc}{\operatorname{ecc}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\Ot}{\tilde O}
\newcommand{\Omt}{\tilde\Omega}
\newcommand{\Tht}{\tilde\Theta}
\newcommand{\Et}{\tilde E}
\title{Nearly Tight Round Bounds for Approximate\\ Eccentricities of Planar Networks}
\hypersetup{pdftitle={Nearly Tight Round Bounds for Approximate Eccentricities of Planar Networks},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study how many rounds a planar network needs in the CONGEST model to approximate the eccentricity of every vertex, and with it the diameter, within a factor $1+\varepsilon$. The network is undirected and unweighted, has $n$ vertices and hop diameter $D$, and knows its embedding. We prove the following.
\begin{itemize}
\item A randomized algorithm approximates all eccentricities in $\Ot(D+\min(n,D^2,1/\varepsilon^2))$ rounds.
\item Every randomized algorithm for the diameter, or for all eccentricities, needs $\Omt(\min(n,D^2))$ rounds when $D$ is at most a small constant times $1/\varepsilon$.
\item For larger $D$ it needs $\Omt(\min(1/\varepsilon^2,n/(\varepsilon D)))$ rounds, and $\Omega(D)$ rounds are always needed.
\end{itemize}
The bounds match up to polylogarithmic factors when $D$ is at most a small constant times $1/\varepsilon$, when $n$ is at least a constant times $D/\varepsilon$, and when $D\ge1/\varepsilon^2$. So in these ranges the round complexity of the problem is determined. The algorithm rests on a packing lemma for distance functions on a face of a planar graph.
\end{abstract}

\section{Introduction}

We work in the CONGEST model on a connected undirected unweighted planar network with $n$ vertices and hop diameter $D$. Messages consist of words of $O(\log n)$ bits, randomness is private, and the embedding is known, given as a rotation system. Vertices know $n$, but not $D$. The notations $\Ot$, $\Omt$ and $\Tht$ hide factors polylogarithmic in $n$.

A \emph{$(1+\varepsilon)$-approximation} of a number $x$ is a value in $[x,(1+\varepsilon)x]$. An algorithm \emph{approximates the diameter} if, with probability at least $2/3$, every vertex outputs a $(1+\varepsilon)$-approximation of it. It \emph{approximates all eccentricities} if, with probability at least $2/3$, all vertices together output $(1+\varepsilon)$-approximations of their eccentricities.

\subsection*{Results}

\begin{theorem}\label{thm:upper}
For every $\varepsilon\in(0,1]$, with high probability, in $\Ot(D+\min(n,D^2,1/\varepsilon^2))$ rounds every vertex $u$ learns a value $\Et(u)$ with $\ecc(u)\le\Et(u)\le(1+\varepsilon)\ecc(u)$. The maximum and the minimum of $\Et$ approximate the diameter and the radius within the same factor, and a convergecast and a broadcast of $O(D)$ rounds tell them to every vertex.
\end{theorem}

\begin{theorem}\label{thm:lower}
There are constants $c,C,\varepsilon_0>0$ such that the following holds for $0<\varepsilon\le\varepsilon_0$. Every randomized algorithm with $B$-bit messages and the embedding as input that approximates the diameter, or all eccentricities, needs in the worst case over planar networks with $n$ vertices and diameter $\Theta(D)$
\begin{itemize}
\item $\Omega(\min(n,D^2)/B)$ rounds, if $C\le D\le c/\varepsilon$ and $n\ge CD$;
\item $\Omega(\min(1/\varepsilon^2,n/(\varepsilon D))/B)$ rounds, if $D\ge C/\varepsilon$ and $n\ge CD$;
\item $\Omega(D)$ rounds, if $C\le D<n$.
\end{itemize}
\end{theorem}

\begin{corollary}\label{cor:tight}
Let $0<\varepsilon\le\varepsilon_0$. In the worst case over planar networks with $n$ vertices and diameter $\Theta(D)$, the round complexity of approximating the diameter, or all eccentricities, is, up to polylogarithmic factors,
\begin{itemize}
\item $\Tht(\min(n,D^2))$ for $C\le D\le c/\varepsilon$ and $n\ge CD$,
\item $\Tht(D+1/\varepsilon^2)$ for $D\ge C/\varepsilon$ and $n\ge CD/\varepsilon$,
\item $\Tht(D)$ for $D\ge1/\varepsilon^2$.
\end{itemize}
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:tight}]
We compare the bound of Theorem~\ref{thm:upper} with those of Theorem~\ref{thm:lower}, where $B=O(\log n)$ in the CONGEST model, so that the factor $1/B$ is polylogarithmic. We may assume that $C\ge1$ and $\varepsilon_0\le\min(1,C^{-1/2})$. An $n$-vertex network has $D<n$.

\emph{Case $C\le D\le c/\varepsilon$ and $n\ge CD$.} Since $D<n$ and $D\le D^2$, we have $D\le\min(n,D^2)$. So the upper bound $\Ot(D+\min(n,D^2,1/\varepsilon^2))$ is $\Ot(\min(n,D^2))$. The first bound of Theorem~\ref{thm:lower} is $\Omt(\min(n,D^2))$.

\emph{Case $D\ge C/\varepsilon$ and $n\ge CD/\varepsilon$.} The upper bound is at most $\Ot(D+1/\varepsilon^2)$. For the lower bound, $n\ge CD$, so the second bound of Theorem~\ref{thm:lower} applies, and $n/(\varepsilon D)\ge C/\varepsilon^2\ge1/\varepsilon^2$, so it is $\Omt(1/\varepsilon^2)$. The third bound applies as well, since $C\le C/\varepsilon\le D<n$, and gives $\Omega(D)$. Together they give $\Omt(D+1/\varepsilon^2)$.

\emph{Case $D\ge1/\varepsilon^2$.} The minimum in the upper bound is at most $1/\varepsilon^2\le D$, so the upper bound is $\Ot(D)$. Here $D\ge1/\varepsilon_0^2\ge C$ and $D<n$, so the third bound of Theorem~\ref{thm:lower} gives $\Omega(D)$.
\end{proof}

For $C/\varepsilon\le D<1/\varepsilon^2$ and $CD\le n<CD/\varepsilon$ the lower bound is $\Omt(D+n/(\varepsilon D))$ and the upper bound is $\Ot(D+\min(n,1/\varepsilon^2))$, and the two can differ. For the radius only the upper bound is stated.

\subsection*{Comparison}

To our knowledge, the previous best round bound that depends on $\varepsilon$ is $\Ot(D+1/\varepsilon^4)$, by a deterministic algorithm~\cite{approx}. The improvement from $1/\varepsilon^4$ to $1/\varepsilon^2$ comes from counting distance vectors that are far apart instead of all rounded vectors (Lemma~\ref{lem:pack}).

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.52\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}@{}}
\toprule
Bound & Rounds\\
\midrule
Previous best bound that depends on $\varepsilon$ & $\Ot(D+1/\varepsilon^4)$, deterministic~\cite{approx}\\
Previous best bound, exact & $\Ot(D^2)$, deterministic~\cite{exact}\\
Theorem~\ref{thm:upper} & $\Ot(D+\min(n,D^2,1/\varepsilon^2))$, randomized\\
Lower bound for the diameter, at diameter $\Theta(1/\varepsilon)$, for small $\varepsilon$ and $n\ge1/\varepsilon$ & $\Omega(\min(n,1/\varepsilon^2)/B)$, implied by~\cite{lower}\\
\bottomrule
\end{tabular}
\caption{Round bounds for eccentricities and the diameter of planar networks.}
\end{table}

For exact distance patterns, there are $O(K^2)$ of them on a face with $K$ edges~\cite{FMW}. Related views of the distances to the vertices of a face appear in sequential algorithms for the planar diameter~\cite{LP,ZP}.

\section{Preliminaries: the framework of~\texorpdfstring{\cite{approx}}{[1]}}\label{sec:prelim}

This section recalls what Sections~\ref{sec:pack} and~\ref{sec:alg} use from~\cite{approx}, which in turn uses the notation of~\cite{exact}. Throughout, $d=d_G$ is the hop distance in the network $G$, and $\rho\ge1$ is an integer, chosen in Section~\ref{sec:alg}. Let $T$ be a BFS tree of $G$ with root $r$, and let $\Delta=\ecc(r)$, so that $D\le2\Delta$.

\subsection{The tree of bags}

A \emph{bag} $X$ has a region graph $R_X$, a subgraph of $G$ with vertex set $V(X)$, and $R_{\mathrm{root}}=G$. The following properties are proved in~\cite[Section~9]{bags} and used in this form in~\cite[Section~2]{exact}.
\begin{enumerate}[(H1)]
\item The tree of bags has height at most a known bound $H=O(\log n)$. A non-leaf $X$ has a path $q_X$ of $T_X$, so of real edges, with at least one edge. Let $S_X=V(q_X)$. A leaf has $\Ot(D)$ vertices.
\item $R_X$ has a spanning tree $T_X$ of diameter $\Ot(D)$. For each depth, every edge of $G$ lies in at most two graphs $R_X$. So the bags of one depth can run a pipelined broadcast or convergecast of $w$ words, in parallel, in $\Ot(D+w)$ rounds.
\item For a child $Y$ of $X$, $V(Y)\subseteq V(X)$ and $R_Y\subseteq R_X$. A vertex $x\notin S_X$ of $V(X)$ lies in exactly one child $Y$ of $X$, and every edge of $R_X$ at $x$ lies in $R_Y$. A path in $R_X$ that avoids $S_X$ lies in one child.
\item All this is built in $\Ot(D)$ rounds, deterministically, and each vertex knows its chain and, for each of its edges, the bags that contain it.
\end{enumerate}
The \emph{chain} of a vertex $v$ starts at the root and goes from $X$ to the child that holds $v$ as long as $v\notin S_X$ and $X$ is no leaf. Let $X^\circ$ be the set of vertices with $X$ on their chain. For a bag $X$ let $Q_X$ be the union of $S_A$ over $A$ on the path from the root to $X$, with $A=X$ included. If $A$ is the parent of $X$, then $X^\circ=V(X)\setminus Q_A$, and $V(\mathrm{root})^\circ=V(G)$.

\begin{lemma}[first hub, from~\cite{exact}]\label{lem:hub}
Let $X$ be a non-leaf and let $u\in X^\circ$ with $u\notin Q_X$. Let $\pi$ be a path in $G$ from $u$ whose vertices before its last one avoid $Q_X$. Then $\pi$ lies in $R_Y$, for the child $Y$ of $X$ that holds $u$.
\end{lemma}

\begin{proof}
Go along the chain from the root to $Y$. Suppose that all vertices of $\pi$ before its last one lie in $A^\circ$, and that all edges of $G$ at them lie in $R_A$, which is true at the root. These vertices are off $S_A$, so by (H3) each lies in exactly one child of $A$, which holds all its edges. Consecutive ones share an edge, so they share the child, which is the next bag on the chain of $u$. So the claim holds for that child. At $Y$ it says that all edges of $\pi$ lie in $R_Y$.
\end{proof}

\subsection{Cutting along a connected subgraph}

For a non-leaf $X$ let $P_X$ be the subgraph of $G$ with the edges of $q_A$ for all $A$ on the path from the root to $X$, and for each such $A$ the edges of the $T$-path from the first vertex of $q_A$ to $r$. Then $P_X$ is connected, consists of real edges, contains $Q_X$, and has $\Ot(D)$ edges. Each face $\Phi$ of $P_X$ is an open disc, bounded by a closed walk of length $K_\Phi$, and $\sum_\Phi K_\Phi=2\abs{E(P_X)}$. The walk passes one corner of $P_X$ per step. A corner is an angle at a vertex $x(o)$ between two edges of $P_X$ that are consecutive around $x(o)$; we call it an \emph{occurrence} $o$. A vertex $v$ off $P_X$ lies in one face $\Phi_v$. An edge of $G$ outside $P_X$ at a vertex of $P_X$ lies in exactly one corner.

Let $L_X=V(P_X)\cap V(X)$, and let $\ell_X$ be the hop metric of $P_X$. For a leaf $X$, the tree $T_X$ is broadcast over itself, in $\Ot(D)$ words, $\ell_X$ is its hop metric, and $L_X=V(X)$. In both cases $\ell_X(x,y)\ge d(x,y)$, since the edges are real. Each $x\in L_X$ announces itself over $T_X$, so every vertex of $X$ knows $L_X$. A vertex of $V(X)$ off $P_X$ lies in $X^\circ$. Let $M_X$ be the number of edges of $P_X$ or, for a leaf, of $T_X$, so $M_X=\Ot(D)$. Every vertex of a non-leaf $X$ computes the faces, walks and corners of $P_X$ after $\Ot(D)$ rounds, and a vertex on $P_X$ knows the corner of each of its edges~\cite[Section~4]{exact}.

\begin{lemma}[from~\cite{exact}]\label{lem:cross}
Let $u,v\in X^\circ$ be off $P_X$, in different children of $X$ or in different faces of $P_X$, and let $\pi$ be a shortest path from $u$ to $v$. Then $\pi$ meets $P_X$. If $b$ is the last vertex of $\pi$ on $P_X$, then the part of $\pi$ from $v$ to $b$ lies in $R_X$, has no edge of $P_X$, and $b\in V(X)$.
\end{lemma}

\begin{proof}
Different faces are separated by $P_X$, and if $\pi$ avoids $P_X$ then by Lemma~\ref{lem:hub} it lies in the child of $u$, and $v$ lies in exactly one child, so the children agree. The part from $v$ to $b$ has no vertex on $Q_X$ before $b$, so by Lemma~\ref{lem:hub} it lies in $R_X$, and it has no edge of $P_X$, since its vertices before $b$ are off $P_X$.
\end{proof}

\subsection{Nets, boundary distances and portals}

The \emph{net} $N_X$ is the first-fit maximal subset of $L_X$, in order of identifiers, whose points are more than $\rho$ apart from each other in $\ell_X$. So every $x\in L_X$ has a point $\mathrm{near}(x)\in N_X$, the first in that order, with $\ell_X(x,\mathrm{near}(x))\le\rho$. All vertices of $X$ compute it locally.

\begin{lemma}[from~\cite{approx}]\label{lem:net}
$\abs{N_X}\le1+3M_X/\rho$.
\end{lemma}

\begin{proof}
For $\rho=1$ the bound follows from $\abs{L_X}\le M_X+1$. For $\rho\ge2$, the balls of radius $\floor{\rho/2}$ around the points are disjoint. If there are at least two points, each ball holds at least $\floor{\rho/2}\ge\rho/3$ edges, since the graph is connected.
\end{proof}

Let $X$ be a non-leaf. Take the graph $W'$ with one node per occurrence $o$ with $x(o)\in V(X)$, one per vertex of $V(X)$ off $P_X$, and the edges of $R_X$ outside $P_X$; an occurrence is simulated by its vertex, and each edge of $W'$ is one edge of $R_X$. Let $K_{\max}$ be the largest $K_\Phi$. Source detection~\cite{LPe} in $W'$ from all these occurrences, to depth $2\Delta+K_{\max}$, takes $\Ot(D)$ rounds. It gives $f_v(o)$ for each $v\in V(X)$ off $P_X$ and each such occurrence $o$ on $\Phi_v$. Let $\mathrm{walk}(o,o')$ be the distance along the walk of $\Phi_v$, and let
\[\tau_v(o)=\min_{o'}f_v(o')+\mathrm{walk}(o',o)\]
for all occurrences $o$ of $\Phi_v$. Each vertex computes this locally. So $\tau_v$ is 1-Lipschitz along the walk, and $\tau_v(o)\ge d(v,x(o))$, since it describes a real walk.

Let $W''_\Phi$ be the part of $W'$ in $\Phi$, with one more cycle around it: one node $\bar o$ per occurrence $o$, edges in both directions between consecutive $\bar o$, of length 1, and one arc from $o$ to $\bar o$ of length 0. It is a directed plane graph in a closed disc with the outer cycle as boundary, and $\tau_v(o)$ is the distance from $v$ to $\bar o$ in it. The depth $2\Delta+K_{\max}$ is enough, since $\tau_v(o)\le D+K_\Phi$: by Lemma~\ref{lem:hub} a shortest path from $v$ to $S_X$ gives an occurrence at distance at most $D$.

\begin{lemma}[arcs, from~\cite{approx}]\label{lem:arcs}
Let $u,v$ lie in $\Phi$, let $f=\tau_u-\tau_v$ on the occurrences of $\Phi$, and let $c$ be a number. Then $\{o:f(o)>c\}$ is an arc of the walk, or empty, or everything. The same holds for $\{o:f(o)<c\}$.
\end{lemma}

\begin{proof}
Otherwise there are positions $p_1,p_2,p_3,p_4$ in cyclic order with $f(p_2),f(p_4)>c\ge f(p_1),f(p_3)$. Take shortest paths $\pi_1,\pi_3$ in $W''_\Phi$ from $u$ to $\bar p_1,\bar p_3$, and $\sigma_2,\sigma_4$ from $v$ to $\bar p_2,\bar p_4$. The set $\pi_1\cup\pi_3$ is connected and holds $\bar p_1$ and $\bar p_3$, so in the disc it separates $\bar p_2$ from $\bar p_4$, or contains one of them. So $\sigma_j$ meets $\pi_i$ at a vertex, for some $j\in\{2,4\}$ and $i\in\{1,3\}$. Exchange the parts after that vertex. Both paths are directed towards the boundary, so $\tau_u(p_j)+\tau_v(p_i)\le\tau_u(p_i)+\tau_v(p_j)$, that is, $f(p_j)\le f(p_i)$. This contradicts $f(p_j)>c\ge f(p_i)$. The second claim follows by exchanging $u$ and $v$.
\end{proof}

\paragraph{Portals.} Start each walk at a canonical corner, say the least by identifiers. Scan the occurrences of $\Phi$ with vertex in $V(X)$, in walk order. The first is a portal, and a later one becomes a portal if it is more than $\rho$ steps behind the last portal. So every such occurrence is at most $\rho$ steps after a portal, and there are $m\le K_\Phi/\rho+1$ portals $o_1,\dots,o_m$. A face with no such occurrence holds no vertex of $X$. For a portal $o$ let $c(o)=\mathrm{near}(x(o))$.

\subsection{The estimates}

Depths run one after the other, top down, and bags of one depth in parallel by (H2). For a non-leaf $X$, $v\in V(X)$ and $x\in L_X$, let $h^X_v(x)=\ell_X(v,x)$ if $v\in P_X$, and otherwise
\[h^X_v(x)=\min_{o\text{ on }\Phi_v}f_v(o)+\ell_X(x(o),x).\]
It is local and describes a real walk, so $h^X_v(x)\ge d(v,x)$. The estimates $e$ satisfy the following invariant: every $v\in V(X)$ knows, for each $c\in N_X$, a value $e_v(c)$ with
\[d(v,c)\le e_v(c)\le d(v,c)+2\rho\cdot\mathrm{depth}(X).\]
At the root, run a BFS from each point of the net, by source detection. Let $X$ have parent $A$. Run source detection in $R_X$ from $N_X$ to depth $2\Delta$, which gives values $b_v(c)$. Each $c\in N_X$ broadcasts its row $e_c(c'')$, $c''\in N_A$, over $T_X$. Then
\[e_v(c)=\min\Bigl(b_v(c),\ \min_{c''\in N_A}h^A_v(c'')+e_c(c'')\Bigr).\]
By Lemma~\ref{lem:net} and (H2), all estimates take $\Ot(D+(D/\rho)^2)$ rounds.

\begin{lemma}[from~\cite{approx}]\label{lem:est}
The values $e_v(c)$ satisfy the invariant.
\end{lemma}

\begin{proof}
Every value describes a real walk or is at least the distance by the invariant, so the lower bound holds. Let $\pi$ be a shortest path from $v$ to $c$. If $\pi$ avoids $P_A$, then $v$ is off $Q_A$, so $A$ is on the chain of $v$, and by Lemma~\ref{lem:hub}, $\pi$ lies in $R_X$, with at most $D$ hops. Otherwise let $p$ be its first vertex on $P_A$. If $v\in P_A$, then $p=v$. Otherwise Lemma~\ref{lem:hub} gives that the part up to $p$ lies in $R_A$, so $p\in L_A$, and this part is a path in the graph $W'$ of $A$, so it gives $f_v(o)\le d(v,p)$ for the corner $o$ of its last edge. Let $c''=\mathrm{near}(p)$. Then $h^A_v(c'')\le d(v,p)+\rho$, and
\[e_c(c'')\le d(c,c'')+2\rho\cdot\mathrm{depth}(A)\le d(c,p)+\rho+2\rho\cdot\mathrm{depth}(A).\]
The sum is at most $d(v,c)+2\rho+2\rho\cdot\mathrm{depth}(A)$.
\end{proof}

\subsection{Values for the eccentricities}\label{sec:ab}

For each $c\in N_X$ let $A_X(c)=\max_{v\in X^\circ}e_v(c)$, computed by a convergecast and a broadcast over $T_X$. For a vertex $u$ and each bag $X$ on its chain, we take, as in~\cite[Section~5]{approx}, the maximum of
\begin{enumerate}[(a)]
\item $e_u(c)$ for $c\in N_X$;
\item $A_X(\mathrm{near}(u))$, if $X$ is no leaf and $u\in L_X$;
\end{enumerate}
and, if $X$ is no leaf and $u$ is off $P_X$, of one value for each face and each class of distance vectors on it, computed from a \emph{token}, which is an offset $\tau_v(o_1)$ of a vertex $v$ in the class. The \emph{rule on children} says which token is used: on the face of $u$ the token must have another child than $u$, and otherwise it is the token of largest offset. Values (a) and (b) are used here unchanged, and the classes are replaced by the centres of Section~\ref{sec:alg}.

\begin{lemma}[from~\cite{approx}]\label{lem:abval}
The values \emph{(a)} and \emph{(b)} are at most $\ecc(u)+(1+2H)\rho$. Let $v$ be a vertex and $X$ the last bag on the chains of both $u$ and $v$. If $X$ is a leaf or one of $u,v$ lies in $L_X$, then one of these values of $X$ is at least $d(u,v)-\rho$.
\end{lemma}

\begin{proof}
In (a), $e_u(c)\le d(u,c)+2\rho H$. In (b), $A_X(\mathrm{near}(u))=e_v(\mathrm{near}(u))$ for some $v$, and this is at most $d(v,u)+\rho+2\rho H$. For the second claim, if $X$ is a leaf, let $c=\mathrm{near}(v)$. Then $e_u(c)\ge d(u,c)\ge d(u,v)-\rho$. If $u\in L_X$, then (b) gives $A_X(\mathrm{near}(u))\ge e_v(\mathrm{near}(u))\ge d(u,v)-\rho$. If $v\in L_X$, then (a) with $\mathrm{near}(v)$ gives the same.
\end{proof}

\section{The packing lemma}\label{sec:pack}

Let $\osc(g)=\max g-\min g$. A family $\Fam$ of functions $f\colon\Z_K\to\Z$, $K\ge2$, has the \emph{arc property} if every $f$ is 1-Lipschitz along the cycle and for $u,v\in\Fam$ and every number $c$ each of the sets $\{u-v>c\}$ and $\{u-v<c\}$ is an arc of the cycle, empty, or everything.

\begin{lemma}\label{lem:pack}
Let $\Fam$ have the arc property and let $\osc(u-v)>s$ for all distinct $u,v\in\Fam$, where $s\ge1$. Then $\abs{\Fam}\le C(1+(K/s)^2)$ for an absolute constant $C$.
\end{lemma}

\begin{proof}
If $\abs{\Fam}\ge2$ then $s<\osc(u-v)\le K$, since the difference has steps of size at most 2 and is closed. Assume this.

\emph{Sets.} Write a step $d=f(i+1)-f(i)\in\{-1,0,1\}$ as two half steps, $1$ as $(+,+)$, $-1$ as $(-,-)$ and $0$ as $(+,-)$. Let $U_f\subseteq[2K]$ be the set of positions of $+$. The walk is closed, so $\abs{U_f}=K$. The three codes are nested, so a position lies in $U_u\setminus U_v$ only at a step where $w=u-v$ increases, and in $U_v\setminus U_u$ only where $w$ decreases. By the arc property the nonzero steps of $w$ are, in cyclic order, first all positive and then all negative. So $U_u\setminus U_v$ and $U_v\setminus U_u$ are separated by a chord, that is, $U_u$ and $U_v$ are weakly separated in the sense of~\cite{OPS}. A step of $w$ by $j$ gives $j$ positions, so $\abs{U_u\setminus U_v}=\abs{U_v\setminus U_u}=\osc(w)$. Write $d(A,B)=\abs{A\setminus B}$, a metric on the $K$-subsets of $[2K]$.

\emph{Diagram.} Extend $\{U_f\}$ to an inclusion-maximal weakly separated family $M$ of $K$-subsets of $[2K]$. By~\cite{OPS}, $\abs M=K^2+1$, and $M$ is the set of face labels of a reduced plabic graph in a disc whose strand $i$ runs from the boundary point $i$ to $i+K\pmod{2K}$. Take the graph bipartite, and contract the two edges at every internal vertex of degree 2 that has no boundary neighbour. This keeps faces, labels, strands and the bipartite colouring, and afterwards all internal vertices have degree at least 3, except at most $2K$ vertices of degree 2 next to the boundary. We use the following facts.
\begin{enumerate}[(i)]
\item A face has $i$ in its label if and only if it lies to the left of strand $i$. An edge carries exactly two strands, which cross on it, and the labels of its two faces have distance 1.
\item Consecutive edges of a strand bound a common face.
\item The family $M$ contains every cyclic interval of length $K$, since such an interval is weakly separated from every $K$-subset.
\item There are fewer than $3\abs M$ edges. Count the edges at the boundary vertices, but not the arcs of the boundary circle. With $V$ internal vertices, $2K$ boundary vertices, $E$ edges and $\abs M$ faces, Euler's formula gives $E=V+\abs M-1$. The degrees add up to $2E\ge(3V-2K)+2K=3V$, so $E\le3\abs M-3$.
\end{enumerate}

\emph{Long strands.} A strand $j\notin\{i,i+K\}$ has its end points on different sides of strand $i$, so it crosses strand $i$ on some edge. These $2K-2$ edges are distinct, since an edge carries only two strands. So from any edge of strand $i$, one of its two directions has at least $K-2$ further distinct edges.

\emph{Growth.} Let $A\in M$ and let $1\le r\le K/2$ be an integer. For an interval $J$ of length $K$ with complement $J^c$, we have $d(A,J)+d(A,J^c)=K$, so some label has distance at least $r$ from $A$. Walk to it through adjacent faces and stop at the first face $J'$ with $d(A,J')=r$. Each of the $r$ elements of $A\setminus J'$ was removed at some step, on an edge with a face at distance less than $r$ from $A$, and that edge lies on the strand of the element. So $r$ distinct strands have such an edge. Follow each of them $r-1$ further edges in its long direction. By (i) and (ii) the smaller distance of the two faces of the edge grows by at most 1 per edge, so all these edges have a face at distance less than $2r$ from $A$. They are $r$ edges on each of $r$ strands, and an edge lies on two strands. So the set $E(A)$ of edges with a face at distance less than $2r$ from $A$ has at least $r^2/2$ elements.

\emph{Count.} An edge in $E(A)\cap E(B)$ gives $d(A,B)\le(2r-1)+1+(2r-1)=4r-1$. So for sets at distance at least $4r+1$ from each other the sets $E(\cdot)$ are disjoint, and there are at most $3(K^2+1)/(r^2/2)$ such sets. For $s\ge4$ take $r=\floor{s/4}\ge s/8$, which is at most $K/2$. For $s<4$ use $\abs{\Fam}\le K^2+1$.
\end{proof}

\begin{corollary}[intervals]\label{cor:int}
Let $\tau_v$ be the boundary distances of Section~\ref{sec:prelim} on a face walk, and let $I$ be an interval of $k\ge1$ steps of the walk. If the restrictions to $I$ of a family of the $\tau_v$ have, for any two distinct members, $\osc$ of the difference over $I$ larger than $s\ge1$, the family has at most $C(1+(k/s)^2)$ members.
\end{corollary}

\begin{proof}
If $I$ is the whole walk, use Lemma~\ref{lem:pack}. Otherwise add to the plane graph $W''_\Phi$ of Section~\ref{sec:prelim}, outside its boundary cycle, a path of $k$ edges between the ends of $I$, with arcs of length 1 in both directions, and take $I$ with this path as the new boundary. The path is as long as $I$, so no distance to an old vertex changes. The new boundary cycle has $2k$ steps, and the exchange argument of Lemma~\ref{lem:arcs} applies to it, so the extended functions have the arc property. Their $\osc$ over the cycle is at least that over $I$.
\end{proof}

\section{The algorithm}\label{sec:alg}

We use the objects of Section~\ref{sec:prelim}: the tree of bags, the paths $P_X$, the sets $L_X$, the nets $N_X$, the estimates $e$ and $h^X$, the functions $f_v$ and $\tau_v$ and the portals. A non-leaf bag $X$ has faces $\Phi$ with closed walks of $K_\Phi$ steps and $\sum K_\Phi\le2M_X=\Ot(D)$. A \emph{participant} of $\Phi$ is a vertex $v\in V(X)$ off $P_X$ with face $\Phi$. It knows $\tau_v$ on all occurrences of $\Phi$, exactly and without further messages. Every occurrence of $\Phi$ with vertex in $V(X)$ is at most $\rho$ steps behind a portal, consecutive portals are more than $\rho$ steps apart, and all vertices of $X$ know the walks and the portals $o_1,\dots,o_m$ of each face.

Let $\eta=O(\log n)$ bound the height of all segment trees below, let $\alpha=3\eta\rho$, and, with $\Delta$ and $H$ as in Section~\ref{sec:prelim}, let
\[\rho=\Bigl\lfloor\frac{\varepsilon\Delta}{2(4+2H+6\eta)}\Bigr\rfloor.\]

\paragraph{Small cases.} If $\rho=0$, then $D=\Ot(1/\varepsilon)$, and the exact algorithm of~\cite{exact} takes $\Ot(D^2)=\Ot(\min(D^2,1/\varepsilon^2))$ rounds up to polylogarithmic factors. A network with $D^2\le1/\varepsilon^2$ is also handled by it, and gathering the whole network takes $O(D+n)$ rounds. The vertices know $n$ and a factor-2 estimate of $D$, so they can choose the cheapest option. From now on $\rho\ge1$.

\paragraph{Centres.} For a face with at least two portals fix a segment tree on its portals, by halving. For a node $I$ with portals $o_i,\dots,o_j$ let $t_v(I)=(\tau_v(o_l)-\tau_v(o_i))_{i\le l\le j}$, and let $k_I$ be the number of steps of the walk from $o_i$ to $o_j$. The nodes of one level have disjoint spans, so $\sum_Ik_I\le K_\Phi$ per level.

We keep the following invariant for a node $I$ of height $g$: all vertices of $X$ know a list of \emph{centres} of $I$, and for each centre $c$ a vector $E_c(I)$, and every participant $v$ has a centre $a_v(I)$ with $\norm{t_v(I)-E_{a_v(I)}(I)}_\infty\le3g\rho$.

A leaf has one centre with vector $(0)$. Let $I$ have the children $I_1$ and $I_2$, with first portals $o_i$ and $o_{i_2}$. The \emph{description} of a participant $v$ is the triple of $a_v(I_1)$, $a_v(I_2)$ and $\delta_v$, where $\delta_v$ is $\tau_v(o_{i_2})-\tau_v(o_i)$ rounded down to a multiple of $\rho$. It has $O(1)$ words and evaluates to the vector with the parts $E_{a_v(I_1)}(I_1)$ and $\delta_v+E_{a_v(I_2)}(I_2)$, which is within $\beta=3(g-1)\rho+\rho$ of $t_v(I)$. Now run $\Theta(\log n)$ phases. In each phase let $U$ be the set of participants without a centre at $I$.
\begin{enumerate}
\item Draw $q_I=\ceil{C'(1+(k_I/\rho)^2)}$ random elements of $U$, or all of $U$ if it is smaller.
\item Broadcast their descriptions. They become centres of $I$, with the vectors their descriptions evaluate to.
\item Every $v\in U$ that finds a centre $c$ with $\norm{t_v(I)-E_c(I)}_\infty\le\beta+2\rho=3g\rho$ takes the first such $c$ as $a_v(I)$.
\end{enumerate}
In step~3 a vertex compares its own exact vector. So the errors of the levels add up, and do not multiply.

\begin{lemma}\label{lem:centres}
With high probability every participant has a centre at every node.
\end{lemma}

\begin{proof}
Let $P\subseteq U$ be maximal such that $\osc(\tau_u-\tau_v)$ over the portals of $I$ is larger than $\rho$ for distinct $u,v\in P$. By Corollary~\ref{cor:int}, $p=\abs P\le C(1+(k_I/\rho)^2)$. Assign every $v\in U$ to a member of $P$ at $\osc$ at most $\rho$. If $v$ and $z$ are assigned to the same member, then $\norm{t_v(I)-t_z(I)}_\infty\le\osc(\tau_v-\tau_z)\le2\rho$, since both vectors are $0$ at $o_i$. If $z$ is drawn, its vector is within $\beta+2\rho$ of $t_v(I)$, so the whole class gets a centre. The classes with at least $\abs U/(2p)$ members hold at least half of $U$, and each of them is missed with probability at most $\exp(-q_I/(2p))\le1/10$ for $C'$ large. So $\E\abs U$ falls by a constant factor per phase. Markov's inequality after $\Theta(\log n)$ phases and a union bound over all nodes and bags, and over the event of equal ranks, give the claim.
\end{proof}

\paragraph{Rounds of one phase of one level.} Fix an order of the nodes $I$, over all faces of $X$, and give $I$ a block of $q_I$ slots. Every participant in $U$ draws a random rank of $\Theta(\log n)$ bits. With high probability no two ranks of one phase and node are equal, and then the $q_I$ smallest ranks belong to a uniformly random subset. Every vertex of $T_X$ sends to its parent, for each $I$ in order, the $q_I$ smallest ranks of its subtree in increasing order, with descriptions, filled up with empty items. The $j$-th item of a block depends only on the first $j$ items of the same block of each child, so a vertex can send its stream one slot after its children. This takes $O(\mathrm{height}(T_X)+\sum_Iq_I)$ rounds, and a broadcast takes the same. Inner nodes have $k_I>\rho$, so
\[\sum_\Phi\sum_Iq_I=O\Bigl(\sum_\Phi(K_\Phi/\rho)^2\Bigr)=O\bigl((M_X/\rho)^2\bigr)=\Ot(1/\varepsilon^2)\]
for each level. With the $O(\log n)$ levels, phases and depths of the tree of bags this is $\Ot(D+1/\varepsilon^2)$ rounds, where the bags of one depth run in parallel as in~\cite{approx}.

\paragraph{Tokens.} At the root of a segment tree, with all portals of $\Phi$, every participant has a centre $a_v$. A face with one portal has one centre, with vector $(0)$. For every face and every centre $a$ in use, a convergecast over $T_X$ finds the largest offset $w=\tau_v(o_1)$ among the participants with $a_v=a$, the child of $X$ that holds a vertex attaining it, and the largest offset in another child. The results are broadcast over $T_X$, together with the values $A_X(c)$ for $c\in N_X$, of Section~\ref{sec:ab}. These are $\Ot(1/\varepsilon^2)+O(M_X)$ keys.

\paragraph{Evaluation.} This is the evaluation of Section~\ref{sec:ab} with the centre vectors in place of the classes of distance vectors. For $u$ off $P_X$, a face $\Phi'$ and a centre $a$ of it, let
\[\val(u,\Phi',a,w)=\min_i\bigl(e_u(c(o_i))+w+E_a(i)\bigr),\]
where the offset $w$ is the largest one, and on the face of $u$ the largest one in another child than that of $u$. Let $E'(u)$ be the maximum of these values and of the values (a) and (b) of Section~\ref{sec:ab} over the bags on the chain of $u$, and let
\[\Et(u)=E'(u)+\rho+\alpha.\]

\begin{lemma}\label{lem:eval}
$\ecc(u)-\rho-\alpha\le E'(u)\le\ecc(u)+(3+2H)\rho+\alpha$.
\end{lemma}

\begin{proof}
The cases (a) and (b) are covered by Lemma~\ref{lem:abval}.

\emph{Upper bound for a token.} Let $v'$ attain the offset $w$. Then $w+E_a(i)\le\tau_{v'}(o_i)+\alpha$ for every $i$. By the rule on children, $u$ and $v'$ are in different faces or different children, so by Lemma~\ref{lem:cross} a shortest path $\pi$ from $u$ to $v'$ meets $P_X$. Let $b$ be its last vertex on $P_X$, so $b\in L_X$. Let $o_b$ be the corner of the last edge of $\pi$ at $b$, and let $o_i$ be a portal at most $\rho$ steps before $o_b$. Then $\tau_{v'}(o_i)\le d(v',b)+\rho$, and $\ell_X(x(o_i),b)\le\rho$, so $d(c(o_i),b)\le2\rho$, and $e_u(c(o_i))\le d(u,c(o_i))+2\rho H\le d(u,b)+2\rho+2\rho H$. So $e_u(c(o_i))+\tau_{v'}(o_i)\le d(u,v')+(3+2H)\rho$.

\emph{Lower bound.} Let $v$ be any vertex, and let $X$ be the last bag on the chains of both $u$ and $v$. If $X$ is a leaf or one of $u,v$ lies in $L_X$, the cases (a) and (b) lose at most $\rho$, by Lemma~\ref{lem:abval}. Otherwise $u$ and $v$ are off $P_X$ in different children. The offset admitted for the centre $a_v$ is at least $\tau_v(o_1)$, so for every $i$
\begin{align*}
e_u(c(o_i))+w+E_{a_v}(i)&\ge d(u,c(o_i))+\tau_v(o_i)-\alpha\\
&\ge d(u,x(o_i))-\rho+d(v,x(o_i))-\alpha\ge d(u,v)-\rho-\alpha.\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
By Lemma~\ref{lem:eval}, $\ecc(u)\le\Et(u)\le\ecc(u)+(4+2H+6\eta)\rho$, and $(4+2H+6\eta)\rho\le\varepsilon\Delta/2\le\varepsilon\,\ecc(u)$, since $\Delta\le D\le2\,\ecc(u)$. The estimates $e$ take $\Ot(D+(D/\rho)^2)=\Ot(D+1/\varepsilon^2)$ rounds by Section~\ref{sec:prelim}.
\end{proof}

\section{The lower bounds}\label{sec:lower}

Let $\mathcal N(S,T)$ be the planar network of~\cite{lower}, with parameters $m\ge1$ and $L\ge m$: two triangular lattices of side $3m$, joined at their corners by three paths of $L$ edges, with two pendant vertices at each of $N=\Theta(m^2)$ places on each side. The pendant vertices at a place form a path of length 2 if the element is in Alice's set $S$ (on the other side: in Bob's set $T$), and are two leaves otherwise. By~\cite{lower} the diameter is $\theta=L+4m+4$ if $S$ and $T$ intersect, and at most $\theta-1$ otherwise, it is at least $\theta-2$, and deciding this in $R$ rounds gives a protocol for set disjointness on $N$ elements with $O(RB)$ bits, since only three edges join the two sides. So $R=\Omega(m^2/B)$.

\paragraph{The embedding as input.} Fix a plane drawing of the lattices and the three paths, and place the pendant vertices of each place in a fixed corner there. The cyclic order at a vertex on Alice's side depends on $S$ only, on Bob's side on $T$ only, and on the paths on neither. So the simulation also works for algorithms that get the rotation system.

\paragraph{Small diameter.} Let $C\le D\le c/\varepsilon$ and $n\ge CD$. Take $L=\Theta(D)$ and $m=\Theta(\min(D,\sqrt n))$, with small constants, and fill up to $n$ vertices with leaves at a corner of Alice's lattice, as in~\cite{lower}. The diameter is $\Theta(D)$, and $\varepsilon(\theta-1)<1$ for $c$ small. So a $(1+\varepsilon)$-approximation separates $\theta$ from $\theta-1$, and $\Omega(\min(n,D^2)/B)$ rounds are needed.

\paragraph{Large diameter.} Let $D\ge C/\varepsilon$ and $n\ge CD$. Replace every edge of the lattices and of the pendant parts by a path of $w$ edges, and each joining path by one of $Lw$ edges, with
\[L=\Theta(1/\varepsilon),\quad w=\Theta(\varepsilon D),\quad m=\Theta\bigl(\min(1/\varepsilon,\sqrt{n/(\varepsilon D)})\bigr),\quad L\ge m,\quad\varepsilon(\theta-1)<1.\]
Both forms of a pendant part have two edges, so the number of vertices, $\Theta(m^2w+Lw)$, does not depend on $S$ and $T$, and it is at most $n$ for small constants. Fill up with leaves at a corner of Alice's lattice as before. Such a leaf is at distance at most $(L+3m+2)w+1\le(L+3m+3)w\le(\theta-1)w$ from the opposite lattice with its pendant parts.

Distances between lattice vertices, ends of joining paths and pendant vertices are multiplied by $w$. An inner vertex of a subdivided lattice edge is within $w/2$ of a lattice vertex, so its distance to every vertex of the other side is at most $(L+4m)w+w/2+2w<(\theta-1)w$. An inner vertex of a subdivided pendant edge is never farther from another vertex than one of the ends of that pendant part is, up to pairs on one pendant part, which are at distance at most $4w$. Two vertices of one subdivided lattice with its pendant parts and leaves are at distance at most $(3m+5)w\le(\theta-1)w$, a vertex of a joining path and a vertex of a lattice with its pendant parts at most $(L+3m+3)w$, and two vertices of joining paths at most $(L+3m)w$. So the diameter is $\theta w$ if $S$ and $T$ intersect, and at most $(\theta-1)w$ otherwise. Since $\varepsilon(\theta-1)w<w$, a $(1+\varepsilon)$-approximation separates the two cases. The two sides are still joined by three paths, so $\Omega(m^2/B)=\Omega(\min(1/\varepsilon^2,n/(\varepsilon D))/B)$ rounds are needed.

\paragraph{All eccentricities.} Let $x=\theta$ or $x=\theta w$ be the diameter of an intersecting instance. If all outputs are correct approximations of the eccentricities, some output is at least $x$ if $S$ and $T$ intersect, and all outputs are below $x$ otherwise, by the choice of $\varepsilon$. So Bob sends one bit that says whether an output on his side reaches $x$, and Alice combines it with her side. The protocol has $O(RB)+1$ bits, and the bounds hold for eccentricities as well. For the diameter Alice reads the output of any of her vertices.

\paragraph{The term $D$.} Let $\ell=\floor{D/3}\ge3$ and $D<n$. Take a path with $3\ell$ edges, and a path with $\ell$ edges whose far end carries $2\ell$ further leaves. Both have $3\ell+1$ vertices. Pad both with $n-3\ell-1$ leaves at the far end, and use the same identifiers, port orders and rotations on the first $\ell$ vertices from the near end. With the same private coins there, the vertex at the near end has the same output in both networks if the algorithm stops within $\ell-2$ rounds. Its eccentricity is at least $3\ell$ in the first network and at most $\ell+1$ in the second, and the same holds for the diameter. For $\varepsilon\le1/2$ the two sets of correct outputs are disjoint, since $(1+\varepsilon)(\ell+1)<3\ell$, so the output cannot be correct with probability $2/3$ in both. The first network has diameter $3\ell$ or $3\ell+1$ and the second $\ell+1$, which is $\Theta(D)$. This completes the proof of Theorem~\ref{thm:lower}.\qed

\section{Numerical checks}

Three scripts, in the folder \path{laif/approximate-eccentricities-planar-networks/sim} of the repository \url{https://github.com/ssenge/LAIF}, test parts of the argument.
\begin{itemize}
\item \path{check_packing.py} takes distance functions of all vertices to the boundary of random planar grids with up to $36\times36$ vertices. It checks the encoding by sets, the chord separation and the identity $\abs{U_u\setminus U_v}=\osc(\tau_u-\tau_v)$, and prints the sizes of greedy packings. They stay below $0.27\,(K/s)^2$. Only vertices connected to the boundary are used, and the pairs are a random sample of 3000 per instance.
\item \path{check_centres.py} builds the centres of Section~\ref{sec:alg} on the same families. It checks the invariant at every node and the two inequalities between $w+E_a$ and $\tau$ that Lemma~\ref{lem:eval} uses, for the largest offset over all participants, without the rule on children.
\item \path{check_subdiv.py} computes the diameter of subdivided networks $\mathcal N(S,T)$ by breadth-first search from every vertex, for selected instances with $m\le2$ and without padding leaves.
\end{itemize}
The scripts do not cover messages and rounds, the tree of bags (tested in~\cite{approx}), or values of $1/\varepsilon$ large enough to show the asymptotic bounds. In \path{check_centres.py} the tolerance $3g\rho$ at the upper nodes is a large part of the range of the vectors, so few centres are in use there.

\section{Scope}

\begin{itemize}
\item The algorithm of Theorem~\ref{thm:upper} is randomized. The deterministic bound stays $\Ot(D+\min(n,D^2,1/\varepsilon^4))$.
\item Theorem~\ref{thm:upper} uses the tree of bags of~\cite{bags}, the framework of~\cite{approx} and the exact algorithm of~\cite{exact}, which are claims with written proofs.
\item For $C/\varepsilon\le D<1/\varepsilon^2$ and $n<CD/\varepsilon$, and for the radius, no matching lower bound is stated.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.

\end{document}